\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage{graphicx,placeins}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1.03in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The first separating loop in heat networks on hyperbolic surfaces},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\inj}{\operatorname{inj}}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\E}{\mathcal E}
\title{The first separating loop in heat networks on hyperbolic surfaces}
\author{Mark Gladden - Astra 6.2\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For a compact surface, integrate a product of scalar heat kernels over the vertices of a graph, with a positive time assigned to each edge. For every integer \(n\ge2\) and every power of two \(q\ge4\), we construct \(q-1\) closed hyperbolic surfaces on which all connected graphs of cycle rank less than \(n\) give identical integrals at all edge times. One bouquet of \(n\) loops at a common choice of times distinguishes every pair. The surfaces cover the same base of genus \(n+q+1\) and have injectivity radius greater than one half. The proof realizes a finite-state joint return moment as a limit of products of heat diagonals on pinching surfaces; it controls the eigenfunctions on the collars as well as the small eigenvalues. Analytic deformation gives thick examples, and contraction of tree edges gives a quartic witness at the same cycle rank. For fixed multiplicity the logarithm of the covering degree grows quadratically in \(n\). We prove a lower bound of the same order for transitive restricted-mark constructions with prime-power stabilizers, not for arbitrary surfaces.
\end{abstract}

\section{Returns measured at the same point}
On a compact surface \(M\), the density of returning to the starting point \(x\) after time \(s>0\) is \(K(s;x,x)\). Its integral against area is the heat trace; its mean for a uniformly chosen starting point is that trace divided by \(\vol M\). For two independent travelers with a common start \(x\), the joint return density is the product of their return densities. We integrate this product against unnormalized area:
\[
  \int_M K(s;x,x)K(t;x,x)\dd x .
\]
For a uniformly sampled start, the mean joint density is this integral divided by \(\vol M\). Knowledge of both separate traces does not by itself give this integral. M\'emoli defined the distribution over points of the volume-scaled heat diagonal at each time, identified its first moment with the trace, and asked whether equal traces can mask different distributions \cite[Defs.~4.1--4.3, Rems.~4.7 and~8.4]{memoli}. Our integral measures a joint moment at two times; a difference in that moment does not by itself identify a difference in either marginal. A finer question is whether tests with sufficiently many independent returns ever become redundant. We exhibit examples with prescribed \emph{first} distinguishing loop order. The upper witness comes from the scalar heat kernel of a closed, constant-curvature surface at strictly positive times, without measuring any point separately.

For a finite connected multigraph \(\Gamma=(V,E)\), including parallel edges and loops at a vertex, choose one time \(t_e>0\) for each edge. Write
\begin{equation}\label{net}
 {\cal A}_{\Gamma}(M;t)=\int_{M^V}
 \prod_{e:u\to v}K_M(t_e;x_u,x_v)\prod_{v\in V}\dd x_v ,
 \qquad b(\Gamma)=|E|-|V|+1.
\end{equation}
Here all vertex measures are Riemannian volume; the arrow is an arbitrary orientation and the scalar heat kernel is symmetric. Our Laplacian is nonnegative. For disconnected graphs the integral is the product of its connected components' integrals. A bouquet of \(n\) loops has one vertex of degree \(2n\). Write \(B_n(M;t)\) for its observable. For a single cycle the semigroup property reduces the observable to the heat trace at the sum of the times, with tree branches integrating out to one.

\begin{theorem}[Exact loop threshold]\label{main}
Let \(n\ge2\), let \(q=2^k\ge4\), and put
\[
  D=(q/2)^n|\SL_n(\F_q)|,\qquad m=n+q+1.
\]
There exist \(q-1\) connected closed orientable hyperbolic surfaces \(M_d\), \(d\in\F_q^\times\), of curvature \(-1\) and injectivity radius greater than \(1/2\), each a degree-\(D\) cover of the same genus-\(m\) surface, such that:
\begin{enumerate}
\item For every connected graph with \(b(\Gamma)<n\) and all positive edge times, \eqref{net} is independent of \(d\).
\item At a common vector of positive times the \(q-1\) values of \(B_n(M_d;t)\) are pairwise different. A single independently timed quartic graph with \(n-1\) vertices also distinguishes all the surfaces.
\end{enumerate}
The genus of each cover is \(1+(n+q)D\). For the fixed topological covers constructed below and a suitable fixed bouquet time vector, the separating base metrics form an open dense subset of marked hyperbolic structures.
\end{theorem}

For \(n=2,\ q=4\), the base has genus seven and the three covers have degree \(240\). They have the same Laplace spectrum with multiplicities, but the integral of the product of two return densities takes three different values at the same two times. At larger thresholds two returns no longer suffice: the witness couples \(n\) returns at one point. No pointwise identification of points on different surfaces is posited.

\begin{cor}\label{scale}
Given integers \(L\ge1\) and \(N\ge2\), there are \(N\) thick, pairwise nonisometric surfaces agreeing through loop order \(L\), first separated at \(L+1\), with \(\log\vol M=O((L+1)^2\log(N+1))\).
\end{cor}
\begin{proof}
Set \(n=L+1\), choose the least power of two \(q\ge N+1\), and retain \(N\) sectors of Theorem~\ref{main}. Gauss--Bonnet gives \(\vol M=4\pi(n+q)D\), and \(|\SL_n(\F_q)|<q^{n^2}\). Distinct heat observables preclude an isometry.
\end{proof}

\paragraph{From groups to geometry.}
The transfer argument below refines the one-element mechanism of Sunada \cite{sunada}. Leininger, McReynolds, Neumann and Reid use special affine groups and translation subgroups in related inverse spectral questions \cite{lmnr}. Sutherland treats marks for subgroup-closed classes and determinant-twisted examples \cite[Prop.~2.2 and Thm.~3.9]{suth}; the tuple calculation below does not assume that a bound on generator number defines a subgroup-closed class. Graph products with independent heat times also occur in the curved-space formalism of Carneiro and von Gersdorff \cite[Sec.~2]{carneiro}. The role of the group here is to leave exactly one determinant unconstrained until a whole ordered basis is visible. It does not follow that a continuum heat test detects that determinant. De Smit, Gornet and Sutton passed from metric graphs to Sunada-isospectral surfaces to distinguish their covering spectra \cite[Thm.~1.2 and Sec.~4]{desmit}. Here we first detect the determinant in a finite diffusion, then realize that diffusion by pinching a surface. Burger's small-eigenvalue asymptotics \cite{burger} explain the finite graph limit. For products of diagonal heat kernels we need uniform control of its eigenfunctions in the collars as well. Finally we deform away from the pinching regime without losing the finite list of strict inequalities. Section~\ref{size} gives a size obstruction confined to a class of group constructions.

\section{Lifting a graph test to a regular cover}
Suppose \(X\) is a closed Riemannian manifold with a free isometric left action of a finite group \(G\). For \(H\le G\) write \(X_H=H\backslash X\). The quotient kernel, with respect to quotient volume, is \(\sum_{h\in H}K_X(t;x,hy)\) at the images of \(x,y\). This follows by summing the fundamental solution over the fiber. Fix a root and a spanning tree of a connected oriented \(\Gamma\). The edges not in the tree are ordered in any fixed way. For \({\bf h}\in G^b\), define \(I_\Gamma({\bf h})\) by integrating the lifted product over \(X^V\), with identity on each tree edge and the respective labels \(h_j\) on the other edges. We suppress the times in this notation.
\begin{lemma}\label{transfer}
One has
\[
 {\cal A}_\Gamma(X_H)=|H|^{-1}\sum_{{\bf h}\in H^b}I_\Gamma({\bf h}).
\]
The integral \(I_\Gamma\) is invariant under simultaneous \(G\)-conjugation of all the labels.
\end{lemma}
\begin{proof}
Lift all vertex integrals and expand all edge sums. Initially the factor is \(|H|^{-|V|}\). Changing the lift at a vertex by \(a_v\in H\) carries an edge label \(h_{uv}\) to \(a_u^{-1}h_{uv}a_v\) in the integral, by invariance of volume and of \(K_X\). With the change at the root fixed to the identity, propagation along the tree makes every tree label the identity in a unique way. Thus each normalized labeling has \(|H|^{|V|-1}\) preimages. Making the same change by an arbitrary \(g\in G\) at every vertex preserves the integral and conjugates all remaining labels.
\end{proof}

For use below, the \emph{mark} of a subgroup \(J\le G\) on the right \(G\)-set \(\Omega_H=H\backslash G\) is \(|\Omega_H^J|\), the number of common fixed points for all of \(J\). If \({\bf s}\in G^b\) generates \(J\) and \(Z_G({\bf s})\) is its joint centralizer, then
\begin{equation}\label{marks}
 |\Omega_H^J|=\frac{|Z_G({\bf s})|}{|H|}
        |H^b\cap (G\cdot{\bf s})|.
\end{equation}
Indeed, \(Hg\) is fixed precisely when \(g{\bf s}g^{-1}\in H^b\), and conjugating into a specified tuple in this orbit has \(|Z_G({\bf s})|\) solutions. Equal-order subgroups with equal marks on all subgroups generated by at most \(L\) elements therefore give identical observables through \(L\).

\section{Translations that leave a determinant unseen}
Let \(K=\F_q\), \(V=K^n\) and \(G=V\rtimes\SL_n(K)\) with the natural linear action. For \(d\in K^\times\) set \(T_d=\operatorname{diag}(d,1,\dots,1)\) and \(H_d=T_d\F_2^n\le V\). Write \(\Omega_d=H_d\backslash G\). Its \(D\) elements are given counting measure.

\begin{lemma}\label{tuple}
The \(H_d\) are pairwise nonconjugate. For \(b<n\), the bijection \(H_1^b\longrightarrow H_d^b\) induced by \(T_d\) sends every tuple into its simultaneous \(G\)-conjugacy class. The basis tuple \({\bf s}_d=(d e_1,e_2,\dots,e_n)\) has \(F=(q/2)^n|\GL_n(\F_2)|\) common fixed points on \(\Omega_d\) and none on \(\Omega_{d'}\) if \(d'\ne d\).
\end{lemma}
\begin{proof}
Conjugation on translations is linear. If \(A\in\SL_n(K)\) carries \(H_d\) onto \(H_{d'}\), then \(T_{d'}^{-1}AT_d\in\GL_n(\F_2)\) has determinant both \(d/d'\) and \(1\). For a short tuple its \(K\)-span is proper. There is an invertible map fixing that span pointwise and acting by \(d^{-1}\) on one complementary line and trivially on a remaining complement. Following this map by \(T_d\) gives an element of \(\SL_n(K)\) taking the tuple to its image. For the full basis, a coset \(H_{d'}g\) is fixed precisely when conjugation by \(g\) takes the ordered basis into \(H_{d'}\). The resulting basis must have determinant both \(d\) and \(d'\), the latter because a subfield change of basis has determinant one. For \(d'=d\) every subfield basis is obtained by exactly one linear part of \(g\), and the translation part is arbitrary. Divide the resulting count \(q^n|\GL_n(\F_2)|\) by \(2^n\).
\end{proof}

We also need connected finite diffusions for every parameter, using few auxiliary directions. Let \(P\) cyclically permute the coordinates, let \(T=I+E_{12}\), and let \(C=\operatorname{diag}(\omega,\omega^{-1},1,\ldots,1)\) for a primitive element \(\omega\in K^\times\). In characteristic two these all have determinant one. Put
\[
   a=(e_1,P),\qquad b=(0,T),\qquad c=(0,C).
\]
The image of their generated subgroup contains the elementary transvections with coefficient \(1\) on each edge of the coordinate cycle, by conjugating \(T\) by \(P\). Commutators along simple directed paths give every off-diagonal unit root, so the image contains \(\SL_n(\F_2)\), hence all coordinate permutations. When \(n\ge3\), conjugating \(I+E_{13}\) by powers of \(C\) gives coefficient \(\omega^i\) for all \(i\). For \(n=2\), the corresponding coefficient on \(E_{12}\) is \(\omega^{2i}\), which again ranges over \(K^\times\). All elementary matrices over \(K\) now occur, giving \(\SL_n(K)\) by elimination. In the affine group \(a^n\) is translation by the nonzero all-ones vector. Its conjugates under the full linear projection give all nonzero translations, proving that \(a,b,c\) generate \(G\).

\section{A finite diffusion with one separating return moment}
For finite graphs, Roberson constructs two targets whose homomorphism counts from a test graph differ exactly when the test admits a weak oddomorphism to a specified connected graph; that graph itself distinguishes the pair \cite[Thm.~3.13 and Lem.~3.14 in the preprint]{roberson}. This is a finite counting criterion, not a heat-kernel comparison on smooth surfaces.

On \(\Omega_d\), let \(P_s\) denote right permutation by \(s\) acting on functions. Take the set of involutive translation labels
\[
 S_0=\{u e_1:u\in K^\times\}\ \cup\ \{e_2,\dots,e_n\}.
\]
Give each of these a positive independent weight \(w_s\). With \(\rho>0\) fixed, define
\begin{equation}\label{gen}
 L_d=\sum_{s\in S_0}w_s(I-P_s)
       +\rho\sum_{r\in\{a,b,c\}}(2I-P_r-P_r^{-1}).
\end{equation}
It is a symmetric nonnegative Laplacian. The last three directions guarantee connectedness, and do not depend on the choice of \(d\) except through the permutation action. For \(t=(t_1,\ldots,t_n)>0\) put
\[
 B_d^{\rm fin}(t)=\sum_{x\in\Omega_d}\prod_{j=1}^n(e^{-t_jL_d})_{xx}.
\]
\begin{prop}\label{fin}
A common positive choice of weights and edge times separates all \(q-1\) values of \(B_d^{\rm fin}\).
\end{prop}
\begin{proof}
A simultaneous derivative, once in each variable at zero, is \((-1)^n\sum_x(L_d)_{xx}^{\,n}\), where the power is of the diagonal \emph{entry}. For \(s\in S_0\), the coefficient of \(w_s\) in the entry is \(1-\mathbf 1_{xs=x}\). In the difference of the entry-power sums for \(d,d'\), extract the coefficient of the squarefree monomial of the \(n\) labels of \({\bf s}_d\). Dividing by \(n!\) gives the difference of the sums over \(x\) of the products of the \(n\) factors \(1-\mathbf 1_{xs=x}\). Expanding, all proper-subset counts cancel by Lemma~\ref{tuple} and \eqref{marks}. The full count gives \((-1)^n F\). No \(\rho\)-term can enter a degree-\(n\) weight monomial. Thus the heat functions for this pair are not identical as functions of weights and times. Matrix exponentials are entire in the relevant real variables, so each pair difference is nonzero on an open dense subset of the common positive parameter orthant. Finitely many such sets have nonempty intersection.
\end{proof}

In the first example \(q=4,n=2\), give the labels on the first coordinate weights \(1,2,3\) and the remaining translation weight \(4\), with \(\rho=1/5\). The three finite spectra coincide: the trace of each power of \(L_d\) is the trace of a common group-algebra element, hence agrees by the one-generator marks. Nevertheless \(25\sum_x (L_d)_{xx}^2\) takes the exact values \(524640,529440,534240\), in the order \(d=1,\omega,\omega+1\).

Here is a count behind those integers. Put \(Z=5L_d\), let \(I_i(x)\) indicate fixation by translation \(i\), and set \((c_1,c_2,c_3,c_4)=(5,10,15,20)\) in the displayed label order. No auxiliary label fixes a coset (its linear part is nontrivial), so \(Z_{xx}=56-\sum_i c_i I_i(x)\). Each translation fixes 48 cosets: of the 15 nonzero vectors of \(\F_4^2\), exactly three belong to each conjugate stabilizer, and the 15 counts agree by transitivity. Two distinct first-coordinate labels cannot both fix a coset, since a subfield basis in a conjugate stabilizer is linearly independent over \(\F_4\). By Lemma~\ref{tuple}, translation four and the first-coordinate label of weight \(j\in\{1,2,3\}\) fix 24 cosets together precisely in the corresponding sector. Squaring and summing gives \(519840+4800j\) in that sector. Figure~\ref{fig:finite} compares this fixation pattern with numerical values at positive times.
\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/finite-witness.pdf}
\caption{Two returns on a finite coset space, \(q=4,\ n=2\). Left: the individual fixed-point counts agree, but the number of cosets fixed by both members of a basis depends on the sector. Right: the finite two-time bouquet, evaluated on each connected 240-state space (rounded values). The first-coordinate labels \(1,\omega,\omega+1\) receive weights \(1,2,3\), where \(\omega^2=\omega+1\). Neither panel measures a hyperbolic surface.}\label{fig:finite}
\end{figure}

\section{Realizing the diffusion by a hyperbolic surface}\label{pinch}
Fix the weights and times supplied by Proposition~\ref{fin}. We use the same gluing instructions in every quotient, and take the neck parameter to zero only after \(n,q\) are fixed. Let \(S\) be the list consisting of \(S_0\) and the three auxiliary labels. There are \(m=n+q+1\) entries. Choose a genus-zero hyperbolic chamber with \(2m\) geodesic boundaries. A pair of boundary components, denoted \(s^+\), \(s^-\), is assigned length \(\ell_s=\epsilon\kappa_s\) for each \(s\in S\). Construct the chamber by a fixed pants decomposition with its other lengths and twists fixed. Its area
\[
 A=4\pi(m-1)
\]
is independent of the positive parameter \(\epsilon\). In the disjoint union of copies indexed by \(g\in G\), glue \(s^+\) of chamber \(g\) to \(s^-\) of chamber \(gs\), reversing the boundary orientation, with identical port coordinates for all copies. This is the regular cover \(X_\epsilon\) of the surface obtained from a single chamber. In particular the deck action is free even when \(s^2=1\): a port with one orientation is never identified with a port of the same orientation. Connectivity follows from generation of \(G\). The quotient by \(H_d\) has chambers indexed by \(\Omega_d\). Write \(M_{d,\epsilon}\) for this quotient. It is oriented and closed, with base genus \(m\). For any choice of \(\epsilon\), Lemmas~\ref{transfer} and~\ref{tuple} prove equality below loop order \(n\).

For the geometry of a collar about a seam of length \(\ell\), use
\[
 \dd r^2+\ell^2\cosh^2r\dd\theta^2,\qquad
 \theta\in\R/\mathbb Z,\quad |r|\le w .
\]
The collar lemma guarantees half-width \(W=\operatorname{arsinh}(1/\sinh(\ell/2))\) \cite{buser}; this need not be the largest embedded collar. For small \(\epsilon\) take \(w=W-2\). The circle at \(w\) has length \(\ell\cosh w\to2e^{-2}\). In the signed coordinate \(z=r-w\) around that circle, the coefficient \(\ell\cosh(w+z)\) tends smoothly to \(2e^{-2}e^z\) on fixed bounded intervals. The only cuffs pinched are the ports: all internal pants lengths and twists remain fixed, and a simple geodesic crossing a cuff pays a uniformly positive collar width. Smooth convergence off the pinched curves \cite[Prop.~A.2 and Lem.~A.7]{rtz}, together with these boundary charts, therefore identifies the connected chamber cores with compact cusp truncations up to uniformly equivalent smooth metrics. The Neumann Poincar\'e and trace inequalities on the fixed truncations give uniform constants on the cores. For endpoint values \(u,v\), constant on their port circles, the harmonic interpolation has constant integrated radial flux. Its Dirichlet energy equals
\begin{equation}\label{cap}
 c(\ell)(u-v)^2,\qquad c(\ell)=
 \left(\int_{-w}^{w}\frac{\dd r}{\ell\cosh r}\right)^{-1}
 =\frac{\ell}{2\arctan(\sinh w)}\sim\frac{\ell}{\pi}.
\end{equation}
There is one interface from \(x\) to \(xs\) for \emph{each} \(x\), not one per unordered pair. Nontrivial involution orbits contribute two parallel interfaces. Consequently the limiting rescaled operator with chamber mass \(A\) is
\[
  \frac{1}{\pi A}\sum_{s\in S}\kappa_s(2I-P_s-P_s^{-1}).
\]
This formula also gives zero energy on a self-loop. Choose \(\kappa_s=\pi A w_s/2\) for the labels in \(S_0\), and \(\kappa_s=\pi A\rho\) for the auxiliary labels. We show that for these choices the limiting operator \(L_d\) controls a nonlinear heat statistic, not just the small eigenvalues. Colbois and Colin de Verdi\`ere compare the rescaled Dirichlet form on the whole low spectral space with the weighted graph form \cite[Lem.~V.1]{colbois}. For a product of heat diagonals we must also control the modes through the collars. Gro{\ss}e and Rupflin bound the first nonconstant eigenfunction when a shortest simple closed geodesic separates \cite[Rem.~3.3]{grosserupflin}; here we need bounds for the whole low cluster.

Figure~\ref{fig:collar} separates the geometric neck from the two estimates needed for a product of diagonal kernels.
\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/collar-diagonal.pdf}
\caption{A single port from chamber \(x\) to \(xs\) (schematic). The waist \(r=0\) is the seam; the outer circles at \(r=\pm w\) lie two units inside the standard collar guaranteed by the collar lemma. The original numerical collar table uses \(W\) and an illustrative \(\lambda=\ell/3\), not the inset. The conductance of this one neck is \eqref{cap}. A nonfixed involution pairs these chambers by two such necks. The estimates at right yield one factor \(A^{-1}\) per heat diagonal and one factor \(A\) from integration of the common chamber, hence \(A^{1-n}\) in \eqref{limit}.}\label{fig:collar}
\end{figure}

\begin{lemma}[Low modes and collar concentration]\label{low}
For a fixed quotient with \(D\) chambers, exactly \(D\) eigenvalues, counting the zero mode, are \(O(\epsilon)\). All remaining eigenvalues are at least \(c>0\) for sufficiently small \(\epsilon\), where \(c\) may depend on the quotient. For any sequence \(\epsilon\to0\), pass to a subsequence. An orthonormal eigenbasis of the low space approaches chamber constants \(\psi_j(x)\) in every finite \(L^p\), \(1\le p<\infty\). The vectors \(\psi_j\) form an orthonormal basis for \(A\) times counting measure and satisfy \(L_d\psi_j=\nu_j\psi_j\), where \(\nu_j=\lim\lambda_j/\epsilon\).
\end{lemma}
\begin{proof}
For any \(u\in H^1\) denote the mean on the chamber cut along seam waists by \(\bar u_x\). There is a cell Poincar\'e inequality
\begin{equation}\label{poincare}
 \sum_{x\in\Omega_d}\int_{\text{cell }x}|u-\bar u_x|^2\dd V
   \le C\int_{M_{d,\epsilon}}|\nabla u|^2\dd V .
\end{equation}
To see the independence of \(\epsilon\), first subtract the core mean on each cell. The core Poincar\'e inequality and the \(H^1\)-trace inequality control its core \(L^2\) norm and the outer traces by its energy. On each half-collar put \(z=w-|r|\), increasing towards the seam. Indeed,
\[
 \ell\cosh(w-z)=\tfrac12\ell e^w e^{-z}(1+e^{-2(w-z)}).
\]
Here \(\ell e^w\to4e^{-2}\) for our two-unit inset; the last factor is between one and two throughout the half-collar. Thus the density is uniformly comparable to \(e^{-z}\). For fixed \(\theta\), apply integration by parts on \([0,w]\) to \(f(z)=u(z,\theta)-u(0,\theta)\). Since \(f(0)=0\), the boundary term at \(w\) is nonpositive, and
\[
 \int_0^w f^2 e^{-z}\dd z\le
 2\left(\int_0^w f^2 e^{-z}\dd z
          \int_0^w |f'|^2 e^{-z}\dd z\right)^{1/2}.
\]
After integration over \(\theta\), add back the outer trace. Its norm is controlled because the boundary circle lengths are uniformly bounded above and below. Replacing the core mean by the best constant on the entire cell can only decrease the left side. This proves \eqref{poincare}.

Following Burger's harmonic-collar test functions \cite[Secs.~1.3--1.4]{burger}, for a chamber vector \(z\) let \(h_\epsilon(z)\) equal \(z_x\) on core \(x\), interpolating harmonically as in \eqref{cap} on each collar. The interpolants are bounded by the largest endpoint value. At bounded depth from an outer circle, their difference from its endpoint tends uniformly to zero: that part of the collar contributes bounded resistance whereas the total resistance is of order \(1/\epsilon\). The area deeper than depth \(R\) in each half-collar is at most \(Ce^{-R}\). Hence \(h_\epsilon(z)\) is \(L^2\)-close to the cellwise constant vector \(z\) and
\[
 \|h_\epsilon(z)\|_2^2\longrightarrow A\sum_x z_x^2,\qquad
 \epsilon^{-1}\E(h_\epsilon(z))\longrightarrow A\sum_x z_x(L_dz)_x .
\]
In finite dimension these limits are uniform on bounded vector sets. The min--max principle bounds the first \(D\) eigenvalues by \(O(\epsilon)\). On the codimension-\(D\) subspace of functions with zero mean on every cell, \eqref{poincare} bounds the Rayleigh quotient below by \(1/C\), proving the gap above the cluster.

Choose normalized low eigenfunctions \(u_j\). Their energies tend to zero. By \eqref{poincare}, the cell means approximate each in \(L^2\). These vectors are bounded and have simultaneous subsequential limits \(\psi_j\), with \(A\sum_x\psi_i(x)\psi_j(x)=\delta_{ij}\). Passing further if necessary, \(\lambda_j/\epsilon\to\nu_j\). The boundary averages at each outer circle converge to the corresponding \(\psi_j(x)\) by the trace inequality on the core. Testing the eigenvalue equation against \(h_\epsilon(z)\) identifies the limits: the integral \(\int \nabla u_j\cdot\nabla h_\epsilon(z)\) on a collar from \(x\) to \(y\) is exactly \(c(\ell)(z_x-z_y)\) times the difference of the two outer averages of \(u_j\). This follows by integration by parts with the harmonic comparison function, whose normal flux is constant in \(\theta\). The right side is \(\lambda_j\int u_j h_\epsilon(z)\). Dividing by \(\epsilon\) and using \eqref{cap} gives \(\sum_x\psi_j(x)(L_dz)_x=\nu_j\sum_x\psi_j(x)z_x\) for all \(z\). The \(D\) orthonormal vectors account for the whole limiting space.

It remains to prevent a low mode's small \(L^2\) error from concentrating near a waist. On the thick cores and outer circles, normalized low eigenfunctions have a uniform sup bound by local elliptic estimates on the thick neighborhoods. Inside a collar, for \(0<\lambda<1/4\), put
\[
 v(r)=\left(\frac{\cosh w}{\cosh r}\right)^{2\lambda}.
\]
For the nonnegative Laplacian, direct radial differentiation gives
\[
 (\Delta-\lambda)v/v = \lambda-4\lambda^2\tanh^2 r>0.
\]
An interior positive maximum of \(u/v\) would contradict \((\Delta-\lambda)u=0\); apply the same argument to \(-u\). As \(v=1\) at both ends and \(v\le e^{2\lambda w}\), with \(\lambda=O(\epsilon)\) and \(w=O(\log(1/\epsilon))\), the thick-part bound extends over every collar. The zero eigenfunction is constant. For \(p\ge2\), the \(p\)-th power of the error in \(L^p\) is at most its squared \(L^2\) norm times its uniform bound to the power \(p-2\). For \(p<2\) use the fixed total area. This proves the asserted convergence on the varying surfaces, with the comparison function held constant on each cell.
\end{proof}

\begin{prop}[Nonlinear diagonal limit]\label{diag}
For fixed positive \(t_1,\ldots,t_n\),
\begin{equation}\label{limit}
 B_n(M_{d,\epsilon};t/\epsilon)\longrightarrow
 A^{1-n}\sum_{x\in\Omega_d}\prod_{j=1}^{n}
 (e^{-t_jL_d})_{xx}.
\end{equation}
\end{prop}
\begin{proof}
For a single fixed time \(s>0\), the low diagonal sum
\(\sum_{j<D} e^{-s\lambda_j/\epsilon}|u_j|^2\)
approaches, in each finite \(L^p\), the cellwise function
\(\sum_{j<D}e^{-s\nu_j}|\psi_j(x)|^2=A^{-1}(e^{-sL_d})_{xx}\).
Here eigenvalues are numbered from zero. Lemma~\ref{low} applies with exponent \(2p\) and the equality is the spectral theorem in chamber mass \(A\). Although the compactness argument used subsequences, this expression is basis independent, including on repeated eigenspaces. Every sequence has a subsequence with the same approximation, so the approximation holds as \(\epsilon\) tends to zero.

For the rest of the diagonal, positivity of the individual squared eigenfunctions and the gap give
\[
 0\le \sum_{j\ge D} e^{-s\lambda_j/\epsilon}|u_j(y)|^2
       \le e^{-c(s/\epsilon-1)}K_{M_{d,\epsilon}}(1;y,y)
       \qquad(s/\epsilon>1).
\]
In this specific family the systole is bounded below by a constant times \(\epsilon\). One way to see this is to use the fixed pants decomposition: cuffs are prescribed, and any simple geodesic not a cuff crosses a cuff and pays at least twice a collar width, bounded below by a positive constant because all cuff lengths are bounded above. The same lower bound holds on covers. The diagonal kernel at time one is consequently \(O(\epsilon^{-2})\) uniformly: distinct lifts of a point to \(\mathbb H^2\) have pairwise separation at least \(c_1\epsilon\). Packing disks of radius \(c_1\epsilon/3\) bounds the number at distances in \([j,j+1]\) by \(C\epsilon^{-2}e^j\). The fixed-time hyperbolic-plane kernel is bounded by \(C'e^{-c_2j^2}\) in that shell, by the hyperbolic heat bound of Davies and Mandouvalos \cite{davies}. Periodization and summation prove the bound. The tail thus converges to zero uniformly. Let \(f_i\) and \(g_i\) denote the continuum diagonal and its cellwise limit at time \(t_i\). Their \(L^n\) norms stay bounded, and \(\|f_i-g_i\|_{L^n}\to0\). Expanding the difference \(\prod f_i-\prod g_i\) one factor at a time, H\"older bounds each integral by the error norm times \(n-1\) bounded norms. Integrating the limiting cell constants contributes the mass \(A\), proving \eqref{limit}. Eigenvalue convergence alone would not justify this product.
\end{proof}

Proposition~\ref{fin} and the common normalization \(A^{1-n}\) show that for a single sufficiently small \(\epsilon>0\) all surface bouquets already have distinct values at the common, strictly positive continuum times \(\tau_j=t_j/\epsilon\). Until now, the separating metric has short geodesics. We next remove that restriction without changing the cover maps or the times.

\section{Thick metrics and a quartic witness}
Let \(g_0\) denote the small-neck base metric just obtained. Fix its times \(\tau\). Every base metric lifts to the same regular topological cover with isometric deck action. Lemmas~\ref{transfer} and~\ref{tuple} thus preserve all the lower-loop equalities throughout the deformation, at every positive time vector. For a metric \(g\) on the base let \(F_{dd'}(g)\) be the difference of the two bouquet integrals on the fixed topological covers with lifted metric. We show that every marked hyperbolic metric \(h\) can be approximated by metrics for which all differences remain nonzero.

In a common marking put \(g_s=(1-s)g_0+s h\). It is positive definite on a neighborhood of the compact interval \(0\le s\le1\). Uniformize to \(h_s=e^{2u_s}g_s\) with curvature \(-1\). For the chosen sign convention the curvature equation is
\[
 \Delta_{g_s}u_s+K_{g_s}+e^{2u_s}=0 .
\]
Uniformization in the fixed conformal class gives existence and uniqueness, with \(h_0=g_0,\ h_1=h\). The derivative in \(u\) is the positive invertible elliptic operator \(\Delta_{g_s}+2e^{2u_s}\). The analytic implicit-function theorem, for instance from \(H^{k+2}\) to \(H^k\) for each fixed integer \(k>1\), gives local real analyticity in \(s\). Uniqueness patches the local solutions.

For completeness, the positive-time kernel integrals inherit this real analyticity. Transfer a lifted Laplacian to a fixed \(L^2\) by multiplication by the square root of the density ratio. Near a real \(s_0\) the resulting second-order operator \(P_s\) has fixed Sobolev domain \(H^2\), coefficients analytic in each fixed Sobolev norm, and remains sectorial in a sufficiently small complex neighborhood. The resolvent on a shifted sectorial contour is analytic by the resolvent identity; integration against \(e^{-\tau z}\) gives the analytic heat operator \cite{kato}. More explicitly, factor
\[
 e^{-\tau P_s}=(1+P_s)^{-k}
 \big[(1+P_s)^{2k}e^{-\tau P_s}\big](1+P_s)^{-k}.
\]
The middle factor is analytic and bounded on \(L^2\) by the same contour formula with its polynomial weight. Elliptic invertibility provides analytic outer factors \(H^{-2k}\to L^2\) and \(L^2\to H^{2k}\). For \(2k>1\), point masses on the compact surface are a norm-continuous bounded family in \(H^{-2k}\), and \(H^{2k}\) embeds in continuous functions. Kernel evaluation on the diagonal is therefore analytic in the sup norm; the lifted density factors undoing unitarization and the volume element are analytic as well. Products and integration give real-analytic \(F_{dd'}(h_s)\).

Every difference is nonzero at \(s=0\). A nonzero real-analytic scalar function has isolated zeros along this path. There are finitely many pairs, so simultaneous nonvanishing occurs arbitrarily close to \(s=1\). Continuity in the metric gives openness. Because the property is unchanged under marked isometry, this proves the density and openness assertion in Theorem~\ref{main}.

To see the thickness explicitly, take the nonempty open set of marked base metrics for which all cuffs of a pants decomposition have lengths strictly between \(1\) and \(2\). A shortest closed geodesic is simple. If it is not a cuff it crosses a cuff, and the collar lemma bounds its length below by \(2\operatorname{arsinh}(1/\sinh 1)>1\). Thus \(\inj>1/2\) there and on each cover. The dense simultaneous separation set intersects this open set. This completes the bouquet part of Theorem~\ref{main}.

For \(n=2\), the bouquet is already quartic. For \(n\ge3\) take a connected four-regular multigraph on \(r=n-1\) vertices: use four parallel edges when \(r=2\), and a doubled \(r\)-cycle when \(r\ge3\). It has \(2r\) edges and cycle rank \(r+1=n\). Give the \(r-1\) edges of a spanning tree time \(\eta\), and assign the remaining \(n\) edges the times \(\tau_j\) in any fixed order. As \(\eta\downarrow0\) the normalized tree kernels become approximate identities. More precisely, sample the root uniformly from normalized area, then each child from the time-\(\eta\) heat kernel of its parent. All positions approach the root in probability: each edge displacement tends to zero by the heat approximate identity, uniformly on the compact surface, and the tree is finite. The non-tree integrand is bounded and continuous. Its expectation therefore tends to the normalized average of the bouquet product. Multiplication by \(\vol M\) recovers the area integrals on both sides. This holds for all sectors at once, so a common \(\eta>0\) preserves every strict separation. A connected quartic vacuum graph with fewer vertices has smaller cycle rank. This proves the remaining assertion of Theorem~\ref{main}; it does not assert separation after summing diagrams or integrating over all proper times.

Figure~\ref{fig:collapse} illustrates the contraction for \(n=3\); the two-state calculation is a check of the operation, not an approximation of a surface.
\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/tree-collapse.pdf}
\caption{Three cycles before and after contraction. Left: only the dashed edge has time \(\eta\); the three solid edges retain their positive times and become three loops at a single vertex in the limit. Right: absolute difference from the limiting bouquet in a separate two-state chain with unit jump rates and solid-edge times \(0.2,\ 0.4,\ 0.7\). Dots are the five computed finite controls, not a fitted convergence rate or surface data.}\label{fig:collapse}
\end{figure}

\FloatBarrier
\section{How large must a restricted-mark cover be?}\label{size}
The equality proof used subgroup marks. For that particular sufficient condition there is a converse cost in covering degree if the stabilizers are \(p\)-groups. It uses Gluck's explicit formula for the primitive idempotents in the rational Burnside algebra \cite[Prop., p.~65]{gluck}; we give the calculation because restriction need not preserve transitivity. In finite geometry, Krotov \cite[Thm.~1]{krotov} identifies the product in \eqref{cost}, without the prefactor \(p/2\), as the minimum total size of a subspace bitrade with equal incidences on all \(L\)-subspaces over \(\F_p\), for admissible dimensions. That counts both sides of a trade; \eqref{cost} bounds the degree of one transitive action and allows nonabelian \(p\)-group stabilizers.

\begin{theorem}\label{bound}
Let \(H,H'\le G\) be nonconjugate subgroups of the same order in a finite group, with \(H\) a \(p\)-group for a prime \(p\). Suppose \(H\backslash G\) and \(H'\backslash G\) have the same marks on all subgroups generated by at most \(L\) elements, for an integer \(L\ge1\). Then their common cardinality satisfies
\begin{equation}\label{cost}
 [G:H]\ \ge\ \frac{p}{2}\prod_{j=0}^{L}(1+p^j).
\end{equation}
\end{theorem}
\begin{proof}
Let \(\xi=[H\backslash G]-[H'\backslash G]\) be the formal difference of the permutation sets. Its \(H\)-mark is \(|N_G(H):H|\), because no conjugate of \(H'\) contains \(H\). Choose an inclusion-minimal subgroup \(P\le H\) whose mark on \(\xi\) is nonzero, say \(a\ne0\). Every proper subgroup of \(P\) has zero mark, independently of its generator number. If \(r\) is the minimum number of generators of \(P\) then \(r\ge L+1\).

Pass to the Frattini quotient \(E=P/\Phi(P)\simeq\F_p^r\). A subgroup mapping onto \(E\) is all of \(P\), since otherwise it lies in a maximal subgroup containing \(\Phi(P)\). The dimension assertion follows from the same observation and \(\Phi(P)=P^p[P,P]\). For each subspace \(U\le E\) of codimension \(c\), set
\[
 b_U=(-1)^c p^{\binom c2-c},\qquad
 e_E=\sum_{U\le E}b_U[E/U].
\]
This element of the rational Burnside ring has mark \(1\) at \(E\) and zero at every proper subspace. In fact \([E/U]\) has \(J\)-mark \(p^c\) for \(J\le U\) and zero otherwise. Summing over \(U\ge J\), with \(j=\mathrm{codim}\,J\), gives
\(\sum_c \genfrac{[}{]}{0pt}{}{j}{c}_{p}(-1)^cp^{\binom c2}=\prod_{i=0}^{j-1}(1-p^i)\),
which is zero for \(j>0\), one for \(j=0\). Here \(\genfrac{[}{]}{0pt}{}{j}{c}_{p}\) is the Gaussian binomial coefficient. Inflating \(e_E\) to \(P\) gives the mark vector supported only at \(P\) by the Frattini property.

Finite virtual \(P\)-sets over \(\mathbb Q\) are determined by all their marks: in the transitive basis \([P/J]\) for conjugacy classes of subgroups, ordering by size gives triangular mark matrix with nonzero normalizer indices on its diagonal. Thus \(\xi\) restricted to \(P\) is \(a\) times this inflated element. Distinct \(U\)'s inflate to nonconjugate normal inverse images in \(P\), so their transitive coefficients do not combine. The hyperplane coefficient \(-a/p\) must be integral. In particular \(|a|\ge p\).

In the inflated transitive basis the absolute sum of the coefficients \emph{weighted by orbit sizes} equals
\[
 |a|\sum_{c=0}^r \genfrac{[}{]}{0pt}{}{r}{c}_{p} p^{\binom c2}
     = |a|\prod_{j=0}^{r-1}(1+p^j).
\]
Both displayed Gaussian binomial identities follow by expanding
\(\prod_{i=0}^{r-1}(1+p^i z)\) and comparing coefficients. At the trivial subgroup the mark of \(\xi\) is zero. Therefore its positive and negative point counts are each half this absolute sum. The restricted \(H\backslash G\) contains at least its positive part; cancellation of common orbits could only have reduced it. This proves \eqref{cost}, since \(r\ge L+1\).
\end{proof}

The bound gives \(\log_p [G:H]\ge1+L(L+1)/2\). In the determinant family with \(q=4\), \(n=L+1\), one has
\[
 |\SL_n(\F_q)|=q^{n^2-1}\prod_{j=2}^n(1-q^{-j}),\qquad
 \log_2 D=2n^2+n+O(1).
\]
Thus the \emph{order of the exponent} is sharp at fixed multiplicity for these restricted-mark constructions. The proof does not give a sharp leading constant. The local relation \(p e_E\) is integral in every codimension. Webster relates his construction of linearly equivalent sets to Gluck's idempotents and uses Frattini quotients for degree \emph{upper} bounds \cite[remark after Thm.~2.3, Thm.~2.6 and Prop.~2.7]{webster}; here the restricted marks give a lower bound. At rank two the local relation is the classical Tornehave--Bouc relation \cite[Thm.~5.3(i)]{bartel}. Its positive and negative parts attain the local bound as arbitrary \(E\)-sets, generally not transitive. This does not construct connected covers attaining equality in \eqref{cost}. Nor is equality of marks proved necessary for two particular manifolds to have equal heat networks.

\section{What the separating experiment measures}
The witnesses use one unmarked point repeatedly or, in the quartic version, unmarked points joined by independently timed edges. The tree-collapse argument is at positive limiting times on all non-tree edges, not a statement about products of singular coincident kernels. For each fixed \(n,q\), the bouquet and quartic witnesses give strict inequalities at suitable common edge times. We obtain no quantitative gap, stable reconstruction rate or explicit thick metric. The constants in the pinching argument are allowed to depend on the cover. In particular, the number of sectors and the loop order are not sent to infinity during the heat-kernel limit.

The lower-loop identity itself applies to any regular realization of the affine group. A genus-three surface group can already surject onto the three generators above, by killing the second generator of each handle. This supplies a common fixed-genus base for the equality assertion alone. The actual higher-loop witness uses \(m\) independent ports and varying genus. We do not infer sharp separation on that genus-three base. The construction concerns scalar heat observables on surfaces; it gives no conclusion about direct hyperbolic four-manifolds or interacting partition functions.

\begin{samepage}
\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations; Astra 6.2 assisted with literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{samepage}

\end{document}